\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,needspace,booktabs}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\ifdefined\pdfgentounicode\input{glyphtounicode}\pdfgentounicode=1\fi
\newtheorem{theorem}{Theorem}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\DeclareMathOperator{\conv}{conv}
\newcommand{\papertitle}{A horizontal contact shift in symmetric decagons}
\hypersetup{pdftitle={\papertitle},pdfauthor={Robert Barritz}}
\PaperTitle{\papertitle}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{14 November 2026}
\begin{document}
\PaperTitleBlock
\begin{abstract}
We shift a corner of the contact-shift decagon horizontally by \(\eta h^2\)
near the orientation tie. The Banach--Mazur distance excess is
\(h+\max\{0,-(2-\sqrt2)\eta/(3-\sqrt2)\}h^2+O(h^3)\).
Under stated predecessor premises, both second-order enclosure switches
move by \(-\eta\). Relative to the unshifted intrinsic cubic coefficient,
the loss is \((2-\sqrt2)\eta/8\) for a rightward shift and
\((2+3\sqrt2)|\eta|/56\) for a leftward shift.
The latter shift increases the gap in \(h\), but increases the distance
enough to reduce the coefficient in the distance scale.
The largest coefficient in this slice occurs at \(\eta=0\).
\end{abstract}
\PaperAssuranceStatus{The results are provisional. A separate AI review
of the proof note found an error in the second-order metric calculation.
A subsequent AI review of the manuscript checked the corrected metric
argument and the enclosure comparisons at their stated scope. The enclosure conclusions
depend on earlier provisional results. Exact checks cover the limiting
metric certificate and selected formulas and enclosures. Establishing the
claims still requires verification of the continuous arguments and their
dependencies. Qualified human mathematical examination and formal proof
verification are undocumented.}

\section{The horizontal contact shift}

For an origin-symmetric planar convex body \(K\) with interior, let
\(N_K(p)=\inf\{t>0:p\in tK\}\). Its vertex index \(V(K)\) is the infimum
of \(\sum_iN_K(p_i)\) over finite sets with \(K\subset\conv\{p_i\}\)
\cite{bl}. Denote by \(W(K)\) the same infimum over parallelograms
centered at the origin. For \(e_1=(1,0)\) and \(e_2=(0,1)\), put
\[
 H=\{(x,y): |x|,|y|,|y-x|\le1\},\qquad
 \delta(K)=\inf\{\rho-1:H\subset AK\subset\rho H,\ A\in GL(2,\R)\}.
\]
The maps in this convention are linear, and \(H\) is affine-regular.
The orientation-switch family of \cite{tie} gives an intrinsic cubic
coefficient \(c_*=(36+35\sqrt2)/48\) after subtracting
\(\delta^2/4\) from \(W-V\). Increasing the split length within the
published construction cannot raise that coefficient \cite{long}.
Here we hold the split amplitude at \(1\) and move a different
contact at order \(h^2\).

The crux is the effect of the same perturbation on two scales.
The six principal contact inequalities give a linear program for the
second-order distance. In the enclosure problem the competing orientation
has one common minimum for \(V\) and \(W\). The gap is therefore bounded
by the clipped diagonal gap even when the two indices switch at different
parameters. Converting that gap to the distance scale exposes the
penalty for moving left.

Write \(r=\sqrt2,\ T=1+r,\ G=2+r,\ s_0=2-r,\ \tau=r-1,\ B=T/2\)
and \(\beta_*=r/3\). For \(h>0\) define
\begin{equation}\label{eq:body}
\begin{gathered}
\beta=\beta_*-\lambda h,\quad P=1+h,\quad \Gamma=G-ah,\quad
\sigma=s_0+(b+s_0-\beta\tau)h,\\
U_y=1+\beta h-\beta h^2/\sigma,\qquad d=\frac{\Gamma h U_y}{1+\Gamma\beta h},\qquad
M=\begin{pmatrix}P&\beta h\\ d&U_y\end{pmatrix},\\
C_v^\eta=\bigl(1-h^2/(1-d)+\eta h^2,P\bigr),\qquad v=(A,D)=M^{-1}C_v^\eta,\\
z=(-s,z_y)=M^{-1}(-\sigma,P-\sigma),\\
w=(-1+h,\Gamma h),\qquad
K=\conv\{\pm e_1,\pm v,\pm e_2,\pm z,\pm w\}.
\end{gathered}
\end{equation}
The vertices \(w,-e_1\) split one hexagon corner, with an opposite
split by symmetry. The insertion \(z\) tends to an interior point of
the edge from \(-e_1\) to \(e_2\). In the image chart of \(M\), only
the \(x\)-coordinate of the corner \(v\) is moved.
Parameters \((a,b,\lambda,\eta)\) lie in a bounded closed box.
All remainders below are uniform on such a box as \(h\downarrow0\).
The path used for equality in the limiting coefficient is
\begin{equation}\label{eq:path}
 a=a_\beta+\sqrt h,\quad b=b_\beta+\sqrt h,\qquad
 a_\beta=\frac{9+8r}{4}+\frac{G\beta}{2},\quad
 b_\beta=\frac{33}{4}-5r+\frac{s_0\beta}{2}.
\end{equation}

The index comparison uses two hexagon premises and the actual-enclosure
comparisons stated and applied in Section~\ref{sec:enclosures}.
Premise H1 is \(V(H)=W(H)=3+2r\) and the bound of six for genuine
enclosing pentagons \cite[Theorem~1.1 and \S5]{hex}.
Premise H2 is the full limiting quadrilateral equality family
\cite[Lemma~3.1]{oct}. The three orientations are named by their
limiting radial rays, \(e_2\) for orientation zero, \(e_1\) for the
competing orientation, and \((1,1)\) for the diagonal.

\begin{theorem}\label{thm:main}
For sufficiently small \(h>0\) the body in \eqref{eq:body} is a genuine
decagon, and
\begin{equation}\label{eq:metric}
\delta(K)=h+\nu(\eta)h^2+O(h^3),\qquad
\nu(\eta)=\max\left(0,-\frac{s_0\eta}{1+s_0}\right).
\end{equation}
This assertion is independent of the index premises.

Under the index premises, orientation zero is excluded and the competing
orientation has a common centered and unrestricted minimum. Along
\eqref{eq:path}, the leading switch constants for the unrestricted and
centered problems are respectively
\begin{equation}\label{eq:switch}
\lambda_V^\eta=\frac{982+637r}{432}-\eta,\qquad
\lambda_W^\eta=\frac{910+709r}{432}-\eta .
\end{equation}
On any bounded box, including across moving ties, the actual gap obeys
\begin{equation}\label{eq:bound}
 W(K)-V(K)\le \frac{\delta^2}{4}+
 \left(c_*-\frac{s_0\eta}{8}-\frac{\nu(\eta)}2\right)\delta^3
 +O(\delta^4).
\end{equation}
For each fixed \(\eta\) the coefficient is attained in the limit along
\eqref{eq:path} with fixed \(\lambda>\lambda_W^\eta\), on boxes
permitting that path. It is strictly below \(c_*\) for fixed
\(\eta\ne0\).
\end{theorem}

\section{The second-order distance}\label{sec:distance}

\subsection{The finite contacts}
The first-order data from \cite[\S\S3 and 5]{cs} are unchanged:
\[
\begin{gathered}
 A=1-(1+\beta)h+O(h^2),\quad D=1-(T+\beta)h+O(h^2),\\
 s=s_0+bh+O(h^2),\qquad z_y=1-s+smh,\quad m=G+r/2+O(h).
\end{gathered}
\]
In the cyclic sequence \(e_1,v,e_2,z,w,-e_1\), the first four ray
determinants have positive limits \(1,1,s_0,\tau\) and the fifth is
\(\Gamma h\). At \(v,e_2\) the turns have limits \(1,s_0\).
At \(z,w,-e_1\) their leading coefficients after division by \(h\) are
\(s_0(G+r/2-T),T\tau,1\), respectively
\cite[\S3.1]{tie}. Moving \(v\) by \(O(h^2)\) preserves all these
signs. Central symmetry gives the other half of the cycle.

Write \(E=Me_1,\ E_2=Me_2,\ J_z=Mz,\ E_w=M(-w)\) and \(C_\eta=C_v^\eta\)
in this section. The outer contact equalities are \(E_x=(C_\eta)_y=(J_z)_y-
(J_z)_x=P\). The inner sides through \(e_1,e_2\) remain \([E,E_w]\) and
\([E_2,J_z]\), with normalized forms \((1,-h/d)\) and
\((-1+h/\sigma,1)\). At \(\eta=0\), the side \([E,C_\eta]\) contains
\((1,1)\) with weight \((1-d)/(1+h-d)\) on \(C_\eta\)
\cite[\S3.1]{tie}. For general \(\eta\), subtract the value of the new
side form at the old interpolation point from one. The slack is
\(\eta h^2\) times that weight times the first coordinate of the new form.
The form tends to \((1,0)\), so the slack is \(\eta h^2+O(h^3)\), with
the exact sign of \(\eta\).

\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Hexagon vertex & Limiting-tight side of \(MK\) & Slack at the vertex\\
\midrule
\(e_1\) & \([E,E_w]\) & \(0\)\\
 & \([E,C_\eta]\) & \(h+O(h^2)\)\\
 & \([-E_2,-J_z]\) & \(h/\sigma\)\\
 & \([E_w,-J_z]\) & \(S_*h^2+O(h^3)\)\\
\((1,1)\) & \([E,C_\eta]\) & \(\eta h^2+O(h^3)\)\\
 & \([C_\eta,E_2]\) & \(h+O(h^2)\)\\
\(e_2\) & \([C_\eta,E_2]\) & \(\beta h+O(h^2)\)\\
 & \([E_2,J_z]\) & \(0\)\\
 & \([J_z,Mw]\) & positive of order \(h\)\\
\bottomrule
\end{tabular}
\end{center}
Slacks use forms normalized to one. The table follows by taking the
limits of the consecutive sides, up to central inversion. For the extra
side at \(e_1\), its form tends to \((1,-1)\), and
\[
 E_w-e_1=-(1+\Gamma\beta)h^2(1,d/h),\qquad S_*=T(1+G\beta_*)>0 .
\]
The heights of \([C_\eta,E_2]\) at \(x=1,0\) are \(1+h+O(h^3)\) and
\(1+\beta h+O(h^2)\). At \(e_2\), the difference between the forms of
\([E_2,J_z]\) and \([J_z,Mw]\), pulled back by \(M\), is
\(k_h(z_y,s)\), where \(k_h/h\to(G+r/2-T)/\tau>0\)
\cite[\S5.1]{tie}. Its value at \(M^{-1}e_2\) is positive of order
\(h\). These are the only additional near-tight inner tests. For the
outer strips, the slack at \(E\) in \(x-y\) is \(d\), and that at \(C_\eta\)
in the \(x\)-strip is \(h+O(h^2)\). At \(E_2\) the slacks in \(y,y-x\)
are \((1-\beta)h+\beta h^2/\sigma\) and \(h+\beta h^2/\sigma\).
At \(E_w\) the two near-tight strips have slack \(h+O(h^2)\).
The other outer tests are strict in the limit.

\subsection{Optimizing the sandwich}
For a relative map \(I+h^2X\), \(X=\left(\begin{smallmatrix}x&y\\q&t\end{smallmatrix}\right)\),
and factor \(1+h+ch^2\), the three outer contacts and the four
second-order inner tests give the limiting system
\begin{equation}\label{eq:lp}
\begin{array}{lll}
x\le c,&q+t\le c,&s_0(x-q)+\tau(t-y)\le c,\\
q\le Gx,&x+y\ge-\eta,&t-y\ge0,\\
x-q\ge-S_* .
\end{array}
\end{equation}

The outer rows evaluate \(X\) at the contact limits \(e_1,(1,1),
(-s_0,\tau)\). For the inner rows evaluate the side forms at the
inverse images of the hexagon vertices. For bounded \(X\), the finite
tests divided by \(h^2\) differ from these rows by \(O(h)\).

\paragraph{The limiting optimum.}
Put \(j=q-x\). The third outer row and \(t-y\ge0\) give
\(j\ge-c/s_0\). Also \(j\le Tx\le Tc\), so \(c\ge0\).
Since \(q+t=j+(x+y)+(t-y)\ge j-\eta\), one also has \(j\le c+\eta\).
Multiplying \(-c/s_0\le c+\eta\) by \(s_0\) gives
\((1+s_0)c\ge-s_0\eta\). These two lower bounds give \(c\ge\nu(\eta)\).
They are attained by
\[
 c=\nu(\eta),\qquad j=-c/s_0,\quad
 x=j/T,\quad q=x+j,\quad y=t=-x-\eta .
\]
Indeed \(q+t=j-\eta\le c\), \(x\le c\), and the other four
principal rows are equalities. The extra row has strict slack
since \(j\le0<S_*\).

At allowance \(c+\epsilon\), add
\((\epsilon/2,-\epsilon/4,\epsilon/2,0)\) to \((x,y,q,t)\).
The three outer margins improve by \(\epsilon/2,\epsilon/2,
(1-\tau/4)\epsilon\). The three principal inner margins improve by
\(T\epsilon/2,\epsilon/4,\epsilon/4\), using \(Gx-q\) for the
first. The extra margin is unchanged. Taking \(\epsilon=L_{\mathrm{met}}h\)
with \(L_{\mathrm{met}}\) sufficiently large absorbs the uniform \(O(h)\) errors.
All other tests keep their strict limiting or first-order slack.
This is an actual upper sandwich at excess \(h+\nu(\eta)h^2+O(h^3)\).
For \(\eta\ge0\), \(M\) itself works at excess \(h\).

\paragraph{Why the limiting program bounds optimal maps.}
Common ball bounds and the upper sandwich give existence by compactness
and bound the optimal maps and their inverses. The limits of relative maps
are symmetries of \(H\), since \(MK\to H\) and the sandwich factor tends
to one. After a symmetry and subsequence, write a relative map
as \(I+\Delta\to I\). If \(\|\Delta\|/h^2\) were unbounded, subtract the
finite contact values before dividing by \(\|\Delta\|\). The resulting
unit limit satisfies the six principal rows of \eqref{eq:lp} with
\(\eta=0\) and outer allowance at most zero: the scaled allowance has
limsup at most zero. The tests with \(O(h)\) slack can only add
constraints. Relaxing the allowance to zero suffices. In that system \(x-q\ge0\) and \(t-y\ge0\), so the
third outer row forces \(x=q,\ t=y\). Now \(q\le Gx,\ x\le0\)
give \(x=q=0\), and \(q+t\le0,\ x+y\ge0\) give \(t=y=0\).
This contradicts the unit limit. Thus \(\Delta=O(h^2)\) uniformly.
The exact outer contact at \(E\) bounds \(c=(\delta-h)/h^2\) below,
and the upper sandwich bounds it above. Dividing the finite contact tests
by \(h^2\) now gives \eqref{eq:lp} with \(O(h)\) errors, hence
\(c\ge\nu(\eta)-O(h)\). This proves \eqref{eq:metric}, including
moving signs of \(\eta\). For \(\eta=0\) the original exact result
\(\delta=h\) applies \cite[\S3.1]{tie}.

\subsection{The shift in the normalized chart}
For fixed \(\eta\ne0\), the shift cannot be absorbed into the other bounded
parameters of the unshifted chart. Indeed a sequence of affine equivalences
fixes the origin by central symmetry, and common ball bounds yield a
subsequential limit preserving \(H\), the split clusters at \(\pm e_1\)
and the edge insertions at \(\pm z_0\), where \(z_0=(-s_0,\tau)\).
After central inversion it fixes \(-e_1\). Only \(z_0\) is on an
edge incident with \(-e_1\), so the limit fixes \(z_0\) as well and is
the identity. Each sufficiently near-identity equivalence preserves
cyclic order and fixes the labels within the split clusters as well
as \(e_2\). It fixes \(e_1,e_2\) and is itself the identity.

Matching \(w\) fixes \(h,a\), and matching \(A\) changes \(\beta\)
by at most \(O(h)\). Before shifting the corner, the expansion is
\[
A-D=rh+\{-G-a-\beta(T+GT+1/s_0)\}h^2+O(h^3).
\]
The second coefficient from \cite[\S5]{cs} is independent of \(b\), so the available
changes alter \(A-D\) by \(O(h^3)\). The actual shift changes it
by \(\eta h^2+O(h^3)\).

\section{The actual enclosure minima}\label{sec:enclosures}

\subsection{Localization and exclusion of orientation zero}
The estimates from \cite[Lemmas~4.1 and 5.1 and \S6]{tie} use
analytic dependence and limiting signs or first-order coefficients
of the contact data. The horizontal shift preserves these data through
first order. We check the persistence of the lower comparisons below
and track the changed higher coefficients in Section~\ref{sec:switches}.
The centered diagonal trial at radial sum \(T\) has cost \(3+2r+O(h)<6\)
and strict unselected margins at the limit \cite[\S5.1]{tie}.
Every extreme enclosing vertex costs at least one, so a minimizer has at most
five vertices. For a triangle, if \(\alpha_i\) are the positive barycentric
coordinates of zero, the opposite ray meets the opposite side at
\(-\alpha_i p_i/(1-\alpha_i)\). The point \(-p_i/N_K(p_i)\) belongs
to \(K\) and hence lies between zero and that side. Thus
\(N_K(p_i)\ge1/\alpha_i-1\),
By Cauchy--Schwarz, \(\sum_i1/\alpha_i\ge9\), so the total cost is
at least six \cite[proof of Lemma~2.2]{nl}.
Common inner and outer radii and the cost bound give compactness of the
vertex lists. If a limiting list loses an extreme vertex, deletion lowers
the limiting cost by at least one, contradicting H1. H1 excludes the
remaining genuine pentagon case. H2 then places the limiting quadrilaterals
in the three full equality segments.

The localized lower comparison for orientation zero uses the inequalities
inside the proof of \cite[Proposition~4.1, (13), (15), (18)--(20)]{nl}
and their transfer in \cite[\S3.2]{tie}. Specifically, the old-octagon jet
has parameters \((-1-\beta_*,-T-\beta_*,1,G)\) in its generic cone.
That octagon lies in a \(1+O(h^2)\) dilation of \(K\) by the common
inball and the preserved first jet. After dilating an actual enclosure,
the coordinate forms at the stars agree to \(O(h^2)\). At the radial
slots the agreement along the limiting ray leaves a loss
\(O(h^2)+O(h)|p_\perp|=o(h)\), where \(p_\perp\) is the transverse
displacement along a localizing sequence. The \(O(h^2)\) shift of \(v\)
preserves those agreements. The comparison is for every nearby actual
enclosure. Its coefficient is \(B(2-r-\beta_*)\), exceeding the
diagonal trial's \(B(-T+2\beta_*)\) by \(3B(1-\beta_*)>0\).
This excludes orientation zero on a common small-\(h\) range.

\subsection{The common competing minimum}
We use the lower objective of \cite[Lemma~4.1]{tie}. Write
\(w=(-U,J)\) and \(\theta=1/\Gamma\). For an actual nearby enclosure
the two radial corners have coordinates \((-Q+\theta y,y)\) and
\((S-\theta Y,-Y)\), with \(Z=Q+S\). The radial gauge lower bounds have
breakpoints \(0,QJ\) and \(0,SJ\) in \(y,Y\), obtained from the
supporting forms through \((-e_1,w)\), \((w,z)\), and the reflected
side through \((e_1,v)\). The other two corners are bounded below by the
tight intersections for the anchors \(e_2,v\) and their inversions.
The anchor determinants tend to \(1-Z\) and the limiting dual weights
are positive. The limiting slopes of the resulting sum, as either
transverse coordinate crosses its two breakpoints at \(Z=T\), are
\(-1/2,\ 1/G-1/2,\ 1/2\). These signs and weights persist on a fixed
neighborhood of the full equality segment because the first jets and
limiting forms are unchanged. Clipping moves each coordinate to the
second breakpoint in the lower objective and puts the radial points at
\(Qw,-Sw\).

In the basis \((-w,e_2)\), put \(u=A/U,\ v_*=D+Ju,\ k=v_*-1\)
and \(\ell_Q=Z-u+kQ,\ \ell_S=Z-u+kS\).
At fixed \(Z\), \(\ell_Q+\ell_S\) is fixed, and subtracting the centered
sum of reciprocals from \(1/\ell_Q+1/\ell_S\) gives
\((\ell_Q-\ell_S)^2/[\ell_Q\ell_S(\ell_Q+\ell_S)]\). With the star coefficient from
\cite[Eq.~(4.3)]{tie}, the excess over the centered lower cost is
\[
 \frac{v_* Z^2}{u}\,
 \frac{k^2(Q-S)^2}{\ell_Q\ell_S(\ell_Q+\ell_S)}.
\]
All denominators are positive near the segment and \(k=(1-\beta)h+O(h^2)\).
At \(Q=S=Z/2\), the two upper anchors lie in the interiors of
their selected sides. The limiting star has \(p_x=p_y/2\), so its
selected gauge is separated from the remaining forms. The unselected
generators and all four turns have strict limiting slack: \(Z/2>1\)
and \(z\) tends to a strict combination of \(-e_1,e_2\).
These tests persist after the shift. The centered construction therefore
attains the lower objective at its optimizing radius near \(T\).
Writing \(X_1=U/A,\ X_2=J+DX_1\), the common value \(C\) is the local
minimum over \(Z\) of the centered expression from \cite[Eq.~(4.4)]{tie}
\begin{equation}\label{eq:competing}
 Z+2+\frac{2\{1-(X_1-X_2)^2Z^2/4\}}{(X_1+X_2)Z/2-1}.
\end{equation}

\subsection{Diagonal clipping and the actual gap}
Put \(L=A-D\) and let \(n_u=(-1+mh,1)\) support \(ze_2\). For
diagonal radial corners \(-Qv,Sv\), the selected star and summed cost are
\begin{equation}\label{eq:star}
 p(Q,S)=\frac{(AS(LQ-1),\,DQ(1+LS))}{AQ+DS-1},\qquad
 F_h(Q,S)=Q+S+n_u\bigl(p(Q,S)+p(S,Q)\bigr).
\end{equation}
With \(Q\le S,\ Z=Q+S\), define
\[
 C_h=\frac{\Gamma}{\Gamma A-D},\qquad
 \mathcal D_g(Q,Z)=(z_y,s)\cdot p(Q,Z-Q),
\]
and let \(Q_g(Z)\) be the nearby root of \(\mathcal D_g=0\).
The actual-enclosure comparison of \cite[\S2.1]{cs} and its uniform form
\cite[Lemma~5.1]{tie} give the diagonal minimizing radii at fixed \(Z\):
\begin{equation}\label{eq:clip}
 Q^\sharp=\max\{1,Z-C_h,Q_g(Z)\},\qquad S^\sharp=Z-Q^\sharp.
\end{equation}
We detail the hypotheses of this use. In the actual-enclosure chart,
the transverse displacements \(\xi,\zeta\) furnish a radial gauge
penalty at least \((|\xi|+|\zeta|)/3\)
\cite[\S3.2]{split}. The sum of the selected tight star differentials
cancels at \(h=0\) for each nearby \(Z\). The anchor determinants and
dual weights remain bounded away from zero. Thus an actual enclosure's
cost bounds the tight radial cost plus a fixed positive multiple of the
transverse and anchor errors, say \(E_{\rm err}\). The body shift
retains all these limiting data. The row \(n_\ell\) through \(z,w\) and
\(n_u\) stay fixed at a given choice of \(a,b,\lambda,h\), with
\(n_u-n_\ell=k_h(z_y,s)\) and \(k_h\asymp h>0\). Hence the gauge hinge
varies by \(O(h)E_{\rm err}\) under the reset.

The exact split-side determinant for a radius \(R=Q\) or \(S\) is
\[
 \frac{AhZ(\Gamma A-D)(C_h-R)}{AR+D(Z-R)-1}.
\]
Its coefficient is comparable to \(h\), so correcting the cap needs at
most \(O(E_{\rm err}/h)\) change in \(Q\) at fixed \(Z\).
The derivative of \(F_h\) in \(QS\) is positive and \(O(h^2)\) on
the common interval, as its first-order jets are unchanged. This
absorbs the repair cost into the transverse and anchor penalty.
The exact anchor and radial incidences persist and the other side and
turn tests have strict limiting slack. On the cap-feasible interval the
first hinge decreases with slope bounded above by a negative multiple
of \(h\) while active, since \(\partial_Q\mathcal D_g\to1/(Z-1)\).
The opposite hinge vanishes for \(S\ge Z/2>\tau Z\).
Once the first hinge vanishes, \(F_h\) increases toward the centered
radius at fixed \(Z\). This yields \eqref{eq:clip} and actual
attainment. The centered comparison uses \(Q=S=Z/2\) and its
strict limiting gauge and cap margins. The bounds extend uniformly
by compactness and the analytic denominators and signs on the fixed
neighborhoods.

Let \(V_d,W_d\) be the resulting diagonal minima. The global
comparison used below is
\begin{equation}\label{eq:min}
 V=\min(V_d,C),\qquad W=\min(W_d,C),\qquad
 W-V=\min\{W_d-V_d,(C-V_d)_+\}.
\end{equation}

\section{Switch positions and the intrinsic cubic bound}\label{sec:switches}
\subsection{Reoptimization and the two switches}
At \(h=0\) all three scalar branches have limiting cost
\(F_0(Z)=Z+2Z/(Z-1)\), minimized at \(T\) with curvature \(r\).
The relaxed diagonal branches share the same first-order function
\[
 f_{1d}(Z)=\frac{Z\{2(1+\beta)+r-(G+r/2)(Z-1)\}}{(Z-1)^2}.
\]
For the competing branch it is \(f_{11}(Z)=-(1+\beta)Z/(Z-1)^2\)
\cite[\S5.2]{tie}. All the scalar expressions have denominators
bounded away from zero on a fixed interval about \(T\).
The stationary drift for \(F_0+hf_1+O(h^2)\) is
\(-f_1'(T)/r\). In particular the two relaxed diagonal roots
have the same first-order drift \(T^2/4+G\beta/2\).
Their values can be computed at the drift radius with
\(O(h^4)\) error, since the radius error is \(O(h^2)\)
and the curvatures remain uniformly bounded and positive.

The change of \(v\) adds \(\eta\) to \([h^2]A\) and leaves
\([h^2]D\) fixed. In \eqref{eq:star} this changes the
second-order relaxed cost at fixed \(Z\) by
\(-\eta Z/(Z-1)^2\), for either pair of radii. One obtains this
by differentiating the two star fractions in \(A\) at \(h=0,A=D=1\)
and summing their numerators. From \eqref{eq:competing},
both \(X_1,X_2\) change by \(-\eta h^2+O(h^3)\).
The competing second-order cost therefore changes by
\(2\eta Z/(Z-1)^2\). The first-order functions and the
second-order value corrections from their stationary drifts are
unchanged. At \(Z=T\) the changes are \(-B\eta\) and \(T\eta\).

The cap and gauge margins at the relaxed endpoint optimum
\(Z_e\) have positive leading terms \(h^{3/2}/T^2\) and
\((T/r)h^{3/2}\) on \eqref{eq:path} in the unshifted construction
\cite[\S5.1]{tie}. To see their response here, differentiate the
diagonal cost change in \(Z\) and divide by the limiting curvature.
The optimizing radius changes by \(-G\eta h^2/4+O(h^3)\).
At fixed \(Z=T\), the changes in \(C_h,\mathcal D_g(1,Z)\) at order \(h^2\)
are \(-2\eta,s_0\eta\). Since \(\partial_Z\mathcal D_g\to-\tau/r\), the
respective changes in \(C_h-(Z_e-1)\) and \(\mathcal D_g(1,Z_e)\) are
\[
 (G/4-2)\eta h^2+O(h^3),\qquad
 (s_0+1/4)\eta h^2+O(h^3).
\]
Thus the positive margins persist at the actual optimum and
\(Q=1\) realizes \(V_d\) on the path. The centered scalar optimum
has strict limiting margins.

Add the second-order changes to the optimized table of
\cite[\S5.2]{tie}. In both \(C-V_d\) and \(C-W_d\) the
coefficient increases by \(3B\eta\). Their original \(h^2\)
coefficients are \(3B(\lambda-\lambda_V^0)\) and
\(3B(\lambda-\lambda_W^0)\), yielding \eqref{eq:switch}. In each optimized branch, the shift
contributes \(\eta h^2\) times its smooth cost sensitivity at \(T\),
up to \(O(h^3)\). Indeed \(\Delta A=\eta h^2+O(h^3)\),
\(\Delta D=O(h^3)\), and each optimizing radius is \(T+O(h)\).
Thus the \(h^{5/2}\) term in each difference stays
\(-J_5 h^{5/2}\) with \(J_5=3+7r/4\). The finite switch
curves along \eqref{eq:path} are therefore
\[
 \lambda_i(h,\eta)=\lambda_i^\eta+\frac{J_5}{3B}\sqrt h+O(h),
 \qquad i=V,W .
\]
Indeed the separately optimized scalar expressions are analytic
in \(\sqrt h\) on the path, and the derivative of each cost
difference divided by \(h^2\) tends to \(3B>0\) in \(\lambda\).
The implicit function theorem gives a unique root near each
leading switch on parameter ranges containing that neighborhood.
For fixed \(\lambda>\lambda_W^\eta\), both minima are diagonal.

\subsection{The cubic change}
For general bounded \(a,b\), put \(d_a=a_\beta-a\),
\(d_b=b_\beta-b\) and \(q_*=\max(0,d_a/T^2,Td_b)\).
The changes in the cap and gauge root are \(O(h^2)\), with a
uniform positive derivative of the gauge residual in \(Q\).
The \(O(h^2)\) radius shifts leave their first-order terms
unchanged. Consequently the first-order displacement
\(Q^\sharp-1=hq_*+O(h^2)\) at the relaxed optimum persists
\cite[\S6]{tie}. The product interval increases by
\(\tau q_*h+O(h^2)\). The product derivative there is
\(T^2h^2+O(h^3)\), so clipping raises the relaxed cost by
\(Tq_*h^3+O(h^4)\).
More explicitly, the added cost at a fixed \(Z\) is the integral
of the product derivative between the endpoint and clipped products.
The clipped radius is uniformly Lipschitz in \(Z\), by the gauge
root derivative and the maximum in \eqref{eq:clip}. Since the
product derivative and its first derivatives are \(O(h^2)\),
the added cost is \(O(h^2)\)-Lipschitz. Strong convexity of the
relaxed endpoint objective then bounds the extra radius change by
\(O(h^2)\) and the corresponding value error by \(O(h^4)\).
This includes simultaneous cap and gauge switches.

For the relaxed gap, write \(\Pi=QS\) and \(\theta=1-mh\).
The rational expression of \cite[\S5]{cs} is
\[
\begin{gathered}
 F_h=Z+\frac{N_0+N_1\Pi}{L_0+L_1\Pi},\quad
 N_0=Z^2(\theta A^2+D^2)-Z(\theta A+D),\\
 N_1=(A+D)ZL(D-\theta A),\quad
 L_0=ADZ^2-(A+D)Z+1,\quad L_1=L^2 .
\end{gathered}
\]
Its derivative in \(\Pi\) is
\((N_1L_0-N_0L_1)/(L_0+L_1\Pi)^2\).
Only \([h^2]L\) changes at the relevant order, by \(\eta\).
Using \(L=rh+O(h^2)\), \(D-\theta A=(G+r/2-r)h+O(h^2)\)
and \(L_0\to(Z-1)^2\), the change in the numerator at
order \(h^3\) is
\[
 2\eta Z(G+r/2-2r)(Z-1)^2-4\eta rZ(Z-1).
\]
The denominator tends to \((Z-1)^4\), and its first-order
coefficient is unchanged. Thus the derivative's cubic
coefficient changes by \(-Tr\eta/2\) at \(Z=T\).
The limiting width \(T^2/4-(T-1)=\tau^2/4\) gives the
relaxed cubic change \(-s_0\eta/8\). The two relaxed costs
can be evaluated at their common drift as above.

Combining this change and the clipping penalty with the
unshifted expansion in \cite[\S6]{tie} gives
\[
 W_d-V_d=\frac{h^2}{4}+
 \left(c_*+\frac{s_0d_a+Gd_b}{8}-Tq_*-\frac{s_0\eta}{8}\right)h^3
 +O(h^4).
\]
Here \(\beta-\beta_*=O(h)\). The threshold contribution
\((s_0d_a+Gd_b)/8-Tq_*\) is nonpositive, since
\(s_0T^2+G/T=2T\). By \eqref{eq:min} the diagonal gap bounds the
actual gap on either side of each switch.

\paragraph{Converting to distance.}
Equation \eqref{eq:metric} gives
\(h^2/4=\delta^2/4-\nu(\eta)\delta^3/2+O(\delta^4)\) and
\(h^3=\delta^3+O(\delta^4)\), proving \eqref{eq:bound}.
A rightward shift costs \(s_0\eta/8\) in the cubic coefficient.
For a leftward shift the construction-scale gain \(s_0|\eta|/8\)
is smaller than the metric penalty \(s_0|\eta|/[2(1+s_0)]\).
Their difference is \(-(2+3r)|\eta|/56\).
On \eqref{eq:path}, \(d_a=d_b=-\sqrt h\), \(q_*=0\) and the
two minima are diagonal when \(\lambda>\lambda_W^\eta\).
The threshold contribution is then \(-\sqrt h/2=o(1)\),
which gives the stated limiting attainment.

\section{Scope, further extensions, and assurance}
\paragraph{Scope and further directions.}
The comparison treats a bounded horizontal shift of one contact with the
other generators held in the specified chart. Bounded \(\lambda\)
means \(\beta-\beta_*=O(h)\). The fixed-\(\beta\) range is treated for
the unshifted construction in \cite[Theorem~2.1]{tie}.
The sharp cubic coefficient
over arbitrary symmetric decagons, coupled contact perturbations, and an
effective common small-\(h\) cutoff remain open.

\paragraph{Research standard, status and verification.}
The author uses his own published \emph{AI Assisted Mathematical Research
Public Release Standard}, version 2.6, editorial edition 2, and its
organization and readability companion \cite{aimr,guide}. The claims are
provisional analytic candidates. The written proof supplies the continuous
steps and identifies the earlier inputs. The support checks verify the
limiting metric certificate, selected algebra and finite enclosures.

\paragraph{AI assistance and actual human assessment.}
Robert Barritz directed the investigation and retains responsibility for the
work. Codex developed the argument, checks and manuscript. ChatGPT (OpenAI) reviewed the proof
note and identified a correction.
Claude (Anthropic) provided adversarial manuscript review of
Revision~1. It checked the corrected theorems at their stated scope
and identified precision and notation issues addressed here.
The report records the scope of both reviews. The extent of the
author's own technical examination is undocumented.

\paragraph{Tools and supporting material.}
The companion \path{PLANAR_DECAGON_HORIZONTAL_CONTACT_SUPPORT_V1_20261114.zip}
includes the exact checks and replay instructions. Its Verification and
Reproducibility Report is at
\path{report/PLANAR_DECAGON_HORIZONTAL_CONTACT_VERIFICATION_REPORT_V1_20261114.pdf}.

\paragraph{Reuse and corrections.}
The intended license for original release material is CC0 1.0.
Third-party material retains its terms. Report corrections with the edition
and affected statement at \url{https://tally.so/r/XxVr7O}.
The author preserves released editions and links substantive corrections
to the affected version.

\clearpage
\Needspace{9\baselineskip}

\end{document}